\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1.08in,vmargin=1.02in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{14465D}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\id}{\mathbb{I}}
\newcommand{\sw}{\operatorname{SWAP}}

\hypersetup{pdftitle={A classically solvable family of eight-point quantum echoes on a square lattice},pdfauthor={Yan Ru Pei}}
\title{\bfseries A classically solvable family of eight-point\\ quantum echoes on a square lattice}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{December 16, 2026}

\begin{document}
\maketitle
\begin{abstract}
A Pauli expansion can spread over exponentially many strings while retaining enough
structure for an eight-point echo to be evaluated exactly. We construct square-lattice
circuits of depth $O(\sqrt n)$ with a linear number of fixed-strength non-Clifford
rotations. Both the raw echo and its difference from a paired Pauli average admit
closed formulas, for zero input and normalized trace. Each of $k=\Theta(n)$
independent gate choices contributes to the variation. With $s$ choices left
random, the conditional variance is of order $s/k^4$. In one version the largest
squared Pauli coefficient of the forward probe is at most $2^{-k}$.
The calculation uses two Pauli expansions whose support differences lie in
subspaces with trivial intersection. It also gives a bounded estimator for
each individual pair of insertions. The construction uses a prescribed schedule
and does not estimate the error of a simulation of a particular device.
\end{abstract}

\section{The observable}

An echo experiment uses the same evolution several times. A classical calculation
must therefore keep track of interference between terms that recur in different
passes. One way to distinguish the effects of these terms is to insert random Pauli
operators partway through the evolution and subtract the resulting average
\cite{google,bermejo}. The question here is when both values can be computed for
a supplied circuit, with enough precision to see how their difference changes
from circuit to circuit.

Let $U=U_sU_p$ act on $n$ qubits, with a specified cut between the prefix and
suffix. The input $\rho$ is either the all-zero state or $\id/2^n$.
Let $M$ be $Z$ on the input probe. For a one-site Pauli $B$ at the output put
\[
 A_P=U_p^\dagger P U_s^\dagger B U_s P U_p,\qquad
 G(P,Q)=\tr\!\left(\rho A_P M A_Q M A_Q M A_P M\right).
\]
The insertions are Hermitian tensor Paulis, with the identity allowed. The word
preceding the last $M$ is Hermitian. Since $\rho$ commutes with $M$, the value
is real. Our three observables are
\begin{equation}\label{eq:targets}
 F=G(\id,\id),\qquad D=\E_{P,Q} G(P,Q),\qquad \Delta=F-D,
\end{equation}
where $P,Q$ are independent and uniform on all $4^n$ labels.
A prescribed finite list of pairs gives a different average, for which one
can evaluate the terms separately.

The key is to follow which Pauli labels can interfere. In this family the
choice of a branch in one expansion leaves a record on data qubits. The
second expansion uses separate qubits to record its choices. The trace
can then be evaluated using only the two resulting labels.

\newpage
\begin{theorem}\label{thm:main}
Let $k=L^2$, where $L\ge2$ is a power of two. Fix $w=1/4$ or $w=1$.
There is a family of circuits on $24k+1$ logical qubits, laid out with bounded
density on a square grid, with nearest-neighbor depth $O(L)$ and $\Theta(k)$
nonshrinking non-Clifford Pauli rotations. Use the input probe $Z_t$ and the
output tag $Z$ specified in Section~\ref{sec:construction}. For either input,
the $k$ parameters $\lambda_j\in\{0,1/2\}$ at the leaves of a binary tree give
\begin{align}
 A_k&=\tfrac12\bigl(1+(3/4)^k\bigr),&
 R&=A_k\left(1-\frac1k+\frac{1}{k^2}\sum_{j\ {\rm leaf}}\lambda_j\right),
 \label{eq:R}\\
 F&=1-4w+(3+R)w^2,&
 D&=(1-w)(1-2w).
 \label{eq:F}
\end{align}
If the leaf choices are independent and fair, fixing any $k-s$ of them leaves
\begin{equation}\label{eq:var}
 \Var F=\Var\Delta=\frac{w^4 A_k^2s}{16k^4}.
\end{equation}
When $w=1$ every squared Pauli coefficient of $U_p M U_p^\dagger$ is at
most $2^{-k}$. When $w=1/4$ this probe has a large Pauli coefficient and
$D=3/8$.

Given the construction parameters, every $G(P,Q)$ is computable in
deterministic polynomial time. A randomized alternative estimates any one of
$F,D,\Delta,G(P,Q)$ to additive error $\epsilon$ with failure probability
at most $\delta$ in time polynomial in $n,\epsilon^{-1},\log(2/\delta)$.
\end{theorem}

With all choices random, resolving the fluctuations calls for error small
compared with $k^{-3/2}$. Even with just one choice random the scale is
$\Theta(k^{-2})$. The probes can be separated by a distance of order $L$.

\paragraph{Relation to previous methods.}
For a fixed Pauli probe, a trace echo can be written as a mean commutation
sign \cite[Supplement, Sec.~III.2.1]{google}. Lewis et al.\
\cite[App.~D.3]{lewis} also use binary independence of rotation axes to propagate
squared Pauli weights without merging paths. Bermejo and Cerezo
\cite[Sec.~IV.4]{bermejo} sample Pauli components for the paired average.
Here two factors can both have many Pauli components. We calculate their
commutation sign for each \emph{fixed} inserted word before any averaging over
the insertions. The binary independence argument enters separately in the
samplers for the two factors.

The construction complements work on typical one-dimensional circuits
\cite{liu,lewis} and numerical approximations to the two-dimensional
scrambling experiment \cite{bermejo,wuttig}. It uses deliberate correlations
between gates. Its formulas give no estimate of simulation bias for the
random instances in \cite{google}.

\section{A sign formula at the cut}

Write $P_a$ for the Hermitian Pauli of label $a\in\F_2^{2n}$. Let $[a,b]$
denote the binary symplectic pairing, so that
$P_aP_b=(-1)^{[a,b]}P_bP_a$. With $\tau=2^{-n}\tr$, these Paulis are an
orthonormal operator basis. At the cut put
\[
 \omega=U_p\rho U_p^\dagger,\quad N=U_p M U_p^\dagger,\quad
 K=U_s^\dagger B U_s,\quad K_P=PKP,\quad H=K_P N K_Q .
\]
Conjugation by the prefix gives
\[
 G(P,Q)=\tr(\omega H N H^\dagger N).
\]
In particular $H$ is unitary, and it need not be Hermitian. Write
$H=\sum_a h_aP_a$ and $N=\sum_b n_bP_b$, where the $n_b$ are real.

\begin{proposition}\label{prop:sign}
Suppose the supports of $h$ and $n$ lie in translates of subspaces $W$ and
$V$, respectively. Assume that $\tr(\omega P_c)=0$ for every nonzero
$c\in V+W$. If $V\cap W=\{0\}$, then
\begin{equation}\label{eq:sign}
 G(P,Q)=\E\,(-1)^{[a,b]},\qquad
 a\sim |h|^2,\quad b\sim |n|^2\quad\text{independently}.
\end{equation}
\end{proposition}

\begin{proof}
The total label in a term is $a+b+a'+b'$. This belongs to $V+W$ because
each affine offset occurs twice. Only total label zero survives, in which case
$a+a'=b+b'\in V\cap W$. Thus $a=a'$ and $b=b'$. The two $H$ coefficients
pair as $h_a\overline h_a$. The product $P_aP_bP_aP_b$ gives the claimed sign.
Both squared coefficient lists sum to one by unitarity.
\end{proof}

The vanishing condition is automatic at normalized trace. For pure input we
will ensure it by a state preparation on the circuit itself. Once the two
labels can be sampled, independent copies of the sign suffice. For $\Delta$
subtract an independent sign obtained with random $P,Q$ from a raw sign.
The difference lies in $[-2,2]$, so
$\lceil8\epsilon^{-2}\log(2/\delta)\rceil$ trials suffice by Hoeffding's
inequality. One can draw a uniform index instead if the target specifies a
finite list.

\paragraph{When the subspaces intersect.}
Let $r=\dim(V\cap W)$. With coefficient access including phases, draw $a,b$
as before and $d$ independently and uniformly in the intersection. An unbiased
estimate is the real part of
\[
 2^r\,\tau(P_aP_bP_{a+d}P_{b+d})\,
 \frac{h_a n_b\overline{h_{a+d}}\,n_{b+d}}
 {|h_a|^2|n_b|^2}.
\]
Indeed the common difference $d$ indexes precisely the surviving terms.
The denominator is positive on the sampling support. For fixed $d$, the second
moment after division by $4^r$ is bounded by
$\sum_{a,b}|h_{a+d}|^2|n_{b+d}|^2=1$. A median of batch means therefore uses
$O(4^r\epsilon^{-2}\log(2/\delta))$ samples. This is a sample bound subject
to the stated access, including arithmetic on the ratios.

The logarithmic-intersection regime also fits the sparse matrix-element
method of Van den Nest \cite[Thm.~3]{nest}. On the affine support box the
matrix of the four-Pauli trace has at most $2^r$ entries of modulus one per
row and column and all other entries zero. Its norm is at most $2^r$, and
the neighbors are enumerated by $d$. With exact efficient sampling and
amplitude access for the product vector $(h_a n_b)_{a,b}$ and efficient
affine descriptions, scaling the matrix by $2^{-r}$ gives that formulation.
The rest of this paper uses $r=0$.

\section{Two Pauli expansions without path collisions}\label{sec:construction}

For each node $j$ introduce a data qubit $j$, a twin $j'$ and a tag $u_j$.
Give each one a separate reference qubit. There will be $4k$ nodes and one
additional qubit $t$. In the prefix first make a Bell pair between each qubit
and its reference, leaving $t$ alone. Use the same gates for the mixed input.
Write $M=Z_t$ and let $m$ denote its label.

\subsection{Prefix}

Order the nodes beginning with the root $0$. Each later node has a set
$\mathcal P_j$ of parents among earlier nodes. In order, apply
$\exp(i\alpha_j R_j/2)$ for
\[
 R_0=X_t X_0,\qquad R_j=X_j\prod_{\ell\in\mathcal P_j} Z_\ell
 \quad(j\ne0),\qquad \sin^2\alpha_0=w,\quad 0<\alpha_0\le\pi/2.
\]
Let $r_j$ be the label of $R_j$ and $V$ their span. The data $X$ masks
are distinct unit vectors, so the $r_j$ are independent. A conjugation at
an anticommuting Pauli $T$ gives
$\cos\alpha_j\,T+i\sin\alpha_j\,R_jT$. At a commuting Pauli it does nothing.
The initial Bell preparation commutes with $M$. Thus the squared coefficients
of $N$ are sampled by the following bit process.
\begin{enumerate}
\item Set $p_0=1$ with probability $w$, and otherwise set it to zero.
\item At node $j\ne0$, if $\sum_{\ell\in\mathcal P_j}p_\ell$ is odd, set
$p_j=1$ with probability $\sin^2\alpha_j$. Otherwise, or on an unsuccessful
draw, set $p_j=0$.
\end{enumerate}
All coins are independent when used. The output is
$b=m+\sum_j p_jr_j$. Indeed each permitted insertion changes its own data
$X$ bit, so distinct histories cannot end at the same label. The test for
anticommutation reads exactly the parent parity.

\subsection{Suffix and fixed insertions}

Define
\[
 K_0=\prod_j\bigl(\sw_{j,j'} Z_{u_j}\bigr),\qquad
 Q_j=Z_jZ_{j'}X_{u_j},\qquad
 K=\exp\!\left(\frac i2\sum_j\beta_j Q_j\right) K_0.
\]
Here $Q_j$ denotes a rotation axis, distinct from the inserted string $Q$.
The axes commute and $K_0Q_jK_0=-Q_j$.
Thus $K$ is a Hermitian involution, obtained by conjugating $K_0$ by
$\exp(i\sum_j\beta_j Q_j/4)$. We implement $K$ as the pullback of $B=Z$
on a chosen tag in Section~\ref{sec:compile}.

Let $S$ be the binary action of the Clifford $K_0$ and $q_j$ the label
of $Q_j$. Put $W=SV+\operatorname{span}\{q_j\}$. The three families
$r_j,Sr_j,q_j$ are jointly independent. In succession they have unit $X$
masks on the data, twins and tags, with no other family contributing to
the corresponding mask. In particular $V\cap W=0$. Every nonzero element
of $V+W$ acts nontrivially on a member of a Bell pair and trivially on
the reference partners. Its expectation after the Bell preparation is zero.
The prefix rotations preserve the linear span of these nonidentity Paulis.
In fact an anticommuting insertion stays in $V+W$ and cannot produce the
identity. This proves the pure-input condition of Proposition~\ref{prop:sign}.

Let $u,v$ label the insertions $P,Q$. Given a sample $b$ from the prefix
process, define
\[
 \gamma=(I+S)(u+v),\qquad a_0=S b+\gamma,\qquad
 \eta_j=[u+v,q_j].
\]
Up to phase, $(P K_0 P) P_b (Q K_0 Q)$ has label $a_0$ by multiplication
of Pauli labels. The exponentials left over in $K_P P_b K_Q$ have angles
$(-1)^{[u,q_j]}\beta_j/2$ on the left of that Pauli and
$-(-1)^{[v,q_j]}\beta_j/2$ on its right. Moving the latter to the left
introduces the sign $(-1)^{[q_j,a_0]}$. Since $Sq_j=q_j$ and $S^2=I$,
we have $[q_j,\gamma]=0$ and $[q_j,a_0]=[q_j,b]=p_j$. It follows that
the two rotations cancel or add according to the bit $p_j\oplus\eta_j$.

Consequently $a$ is sampled by starting at $a_0$ and independently adding
$q_j$ with probability $\sin^2\beta_j$ at those nodes where
$p_j\oplus\eta_j=1$. The joint independence of the binary labels prevents
merging both within one prefix history and between distinct histories. This
establishes the claimed sampler for $|h|^2$ and its support in $Sm+\gamma+W$.

For later use, let $p'$ be a second independent prefix history and let
$b'=m+\sum_jp'_jr_j$. Write $\lambda_j=\cos(2\beta_j)$ at every node.
The base pairing is $[Sb,b']=p_0+p'_0$ modulo two because $Sr_i$ and $r_j$
commute for every $i,j$, and only the root anticommutes with $M$. Each added
$q_j$ changes the sign precisely when $p'_j=1$. Taking $0^0=1$, averaging the additions gives
\begin{equation}\label{eq:insert}
 G(P,Q)=\E_{p,p'}(-1)^{p_0+p'_0+[\gamma,b']}
      \prod_j \lambda_j^{(p_j\oplus\eta_j)p'_j},
\end{equation}

\section{Computing the signal}

\subsection{The raw and averaged words}

Call a history seeded if $p_0=1$. Otherwise all its bits vanish. At $P=Q=\id$
two unseeded histories give $+1$ and exactly one seeded history gives $-1$.
Conditional on both being seeded, write
\[
 R=\E\left[\prod_{j:p_j=p'_j=1}\lambda_j\ \middle|\ p_0=p'_0=1\right].
\]
Thus $F=(1-w)^2-2w(1-w)+w^2R$.

For the paired average we may use the trace, since each fixed word already
agrees with its trace value. Let $\overline N=\E_P K_P N K_P$.
Cyclicity and independence give $D=\tau(\overline N N\overline N N)$.
The map $T\mapsto \E_P K_P T K_P$ multiplies the Pauli $P_a$ by
$\tau(K P_a K P_a)$. Indeed a coefficient at label $c$ of $K P_a K$
acquires the sign $(-1)^{[u,a+c]}$, which averages to zero unless $c=a$.
The multiplier is one at $m$ because $K$ commutes with $M$. At $m+z$,
$0\ne z\in V$, the expansion of $K P_{m+z}K$ is supported in
\[
 m+Sz+\operatorname{span}\{q_j\}.
\]
This misses $m+z$ by transversality. Hence $\overline N=n_m M$ with
$n_m^2=1-w$. Finally, $\tau(M N M N)=1-2w$ since exactly the seeded
labels anticommute with $M$. This gives~\eqref{eq:F} and
\[
 \Delta=-w+(1+R)w^2 .
\]

\subsection{A tree and two groups}

Use a full balanced binary tree with $k$ leaves and $2k-1$ nodes including
the root. Add one selector and two groups of $k$ nodes each.
The following rules specify the parent sets and the remaining angles.
\begin{center}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\hline
Node & Parents in the prefix & $\alpha_j$\\
\hline
Left child & Tree parent & $\pi/4$\\
Right child & Tree parent and left sibling & $\pi/2$\\
Selector & Root & $\pi/4$\\
First group & Selector & $\pi/4$\\
Second group & Root and selector & $\pi/4$\\
\hline
\end{tabular}
\end{center}
Order each left child before its right sibling. For the suffix take
$\beta_j=0$ on internal tree nodes and the selector, $\beta_j=\pi/4$
on both groups, and $\beta_j\in\{\pi/4,\pi/6\}$ on the leaves. Thus
$\lambda_j$ is one at each internal node and the selector, zero on both
groups, and either zero or one half on a leaf.

Given a seeded parent, the left bit is fair and the right bit is its
complement. A parent with bit zero has two zero children. A seeded tree
therefore carries exactly one path, ending at a uniform leaf. Independently,
the selector enables exactly one group and produces $k$ independent fair
bits there. The disabled group stays zero. This proves the bound $2^{-k}$
on each squared coefficient of $N$ when $w=1$.

Two independent seeded histories choose different groups with probability
$1/2$. In that case the group contribution to the product is one. In the
same group the product survives precisely when the two bit strings have
no common one. That event has probability $(3/4)^k$. The mean group
contribution is therefore $A_k$. The leaf contribution is one for different
leaves and $\lambda_j$ if both choose leaf $j$, an event of probability
$1/k^2$. Multiplying the two means gives~\eqref{eq:R}. Each unfixed
leaf parameter has variance $1/16$ and coefficient $w^2 A_k/k^2$ in
both $F$ and $\Delta$. Independence proves~\eqref{eq:var}.

\paragraph{Exact evaluation with insertions.}
For a specified $P,Q$, first enumerate the possible tree and selector
outcomes in~\eqref{eq:insert}. Each history has one empty case and $2k$
seeded cases. For each pair of cases the remaining random bits are
independent across nodes, each either zero or fair. The sign
$(-1)^{[\gamma,b']}$ is $(-1)^{[\gamma,m]}$ times the product of
$(-1)^{[\gamma,r_j]p'_j}$ over nodes. The remaining average thus factors.
At a group node take the mean of
\[
 (-1)^{[\gamma,r_j]p'_j}\lambda_j^{(p_j\oplus\eta_j)p'_j}
\]
over at most four bit pairs. All other factors are fixed. There are
$O(k^2)$ cases with $O(k)$ factors per case after computing the binary
pairings. All numbers are dyadic with polynomial bit lengths, since $k$
is a power of two and each factor uses a bounded number of fair bits.
This proves deterministic polynomial cost, also for a finite list with
an additional factor equal to its length. The ideal average instead uses
the formula for $D$ directly.

\section{Local implementation}\label{sec:compile}

\paragraph{The prefix.}
Use an $L$ by $L$ grid of constant-size cells. Put one leaf and one node
of each group in every cell. To place the internal nodes, alternately bisect
the grid along a longest side. Within a block of $m$ leaves the $m-1$
internal nodes can occupy distinct cells. Inductively, place the parent in
one of the two cells left unused by its child blocks. There remains one
unused internal slot in the block. Put the selector and $t$ near the root.

A sibling pair and its parent occupy one block. Route those qubits by
nearest-neighbor swaps, perform the two rotations and restore the layout.
Disjoint blocks at the same level run in parallel. At level $\ell$ from the
root the maximum diameter is $O(L2^{-\ell/2})$, whose sum is $O(L)$.
For a group, conjugate parallel single-qubit $X$ rotations by a product
of controlled $Z$ gates joining each common parent to all targets.
Such a star collects the target parity by a CNOT tree to a target near
the control, applies one controlled $Z$ and reverses the tree. A grid tree
of bounded degree and height $O(L)$ suffices, with a constant number of
substeps per level. This procedure works on arbitrary target states.

\paragraph{The suffix.}
In pullback order, spread $B$ to the product of all tag $Z$ operators
using a CNOT tree rooted at the chosen tag. A local Hadamard on each tag
maps its $Z$ to $X$. Conjugation by SWAP controlled by that tag appends
the data--twin SWAP to the tag $X$. A second Hadamard gives $K_0$.
Now conjugate by the disjoint rotations about $Q_j$ described above.
Each cell has bounded size. A Pauli rotation is implemented by local
basis changes, parity collection, a $Z$ rotation and uncomputation.
A controlled SWAP decomposes into two CNOTs and a Toffoli. The latter
is locally equivalent to a three-bit controlled sign, obtained by expanding
the projector $(I-Z_1)(I-Z_2)(I-Z_3)/8$ in commuting Paulis.
The tree, two groups, selector and root use $4k$ nodes in total.
The two groups alone supply linearly many fixed-angle non-Clifford rotations. The combined depth is $O(L)$.

\newpage
\paragraph{A fixed entangler.}
One possible native gate is iSWAP followed by controlled phase $-0.35$
radians. This choice illustrates the gate type in~\cite{google}. It fixes a
model angle and permits repeated contacts. In moving wire labels the gate is
$\operatorname{diag}(1,i,i,e^{-0.35i})$, equivalent up to one-site phases
to controlled phase $\chi=\pi-0.35$ modulo $2\pi$. Correcting a control
phase and changing the target basis gives a controlled rotation of angle
$\chi$ around any axis. Use two contacts on the same edge, tracking the
same control in the moving labels. The permutations cancel. Choose axes
with dot product $\cot^2(\chi/2)\in[0,1]$. The scalar part of the conditional
rotation product is
\[
 \cos^2(\chi/2)-\sin^2(\chi/2)\cot^2(\chi/2)=0 .
\]
The result is a controlled half turn and hence a CNOT up to local gates.
Two identical equatorial quarter turns give a half turn. Two equatorial
half turns with adjustable relative azimuth give an arbitrary $Z$ rotation
up to global phase. A fixed change of basis then supplies the remaining
Euler rotations. All this takes constant overhead per neighboring gate.

The exact formulas refer to the logical parameters. They assume the
construction is supplied, with no need to infer it from a compiled circuit.
For a numerical compilation let $E$ be the sum of operator norm errors in
one copy of $U$ after aligning irrelevant phases. Telescoping the eight
traversals bounds the error by $8E$ per word and $16E$ per difference.
The chosen angles admit polynomial-bit approximations. In particular one
can take $E=o(k^{-2})$, below the smallest nonzero standard deviation in
\eqref{eq:var} for fixed $w$. This completes the proof of
Theorem~\ref{thm:main}.

\paragraph{Scope and disclosure.}
The results are analytical. No hardware measurements or empirical timing
data enter the proofs. AI tools assisted with the derivations, literature
search, informal proof checks and writing.

\end{document}